\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\OO}{\mathcal O}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Discriminants of projective hypersurfaces\\
and plane cubics, after Demazure and Mordant\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro
mode) and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}\\[0.6em]
\large Cohomology and motives IV: schemes, XII}
\author{}
\date{30 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Demazure's integral discriminant and Mordant's relative construction
give the precise setting for two unsigned leaves in the Grothendieck
archive on equations of hypersurfaces. We apply these known theorems
to correct the proposed coefficient degree and record both the
equation-line and determinant twists over an arbitrary base.
A smooth conic in characteristic two shows why the universal
normalization must precede specialization. For a smooth plane
cubic, adjunction identifies the discriminant line with the twelfth
power of the Hodge line and recovers the equation weight six in the
archive's tangent-line convention. The statements retain the
nonzero-fibre condition required by the smoothness interpretation.
\end{abstract}

\section{The discriminant line and the cubic equation}

This twelfth paper of \emph{Cohomology and motives IV: schemes}
returns from the local algebra of Papers IX--XI to equations in
projective bundles. Unsigned notes in the Grothendieck archive,
cote 23, scans 005--006, compute the equation weight of an elliptic
cubic and propose a discriminant for a relative hypersurface
\citep{ArchiveDiscriminants}. The cubic calculation is correct.
The following leaf assigns the discriminant the coefficient degree
$(r+1)(d-1)$ for degree-$d$ forms on projective $r$-space; the
correct degree is $(r+1)(d-1)^r$. Ternary cubics distinguish the
two expressions, whereas binary forms and quadrics do not.

Throughout, rings are commutative with identity. We use the
quotient convention
\[
 \mathbf P(E)=\Proj(\Sym E),\qquad
 \pi^*E\longrightarrow\OO_{\mathbf P(E)}(1).
\]
For an invertible sheaf $L$, write $L^m=L^{\otimes m}$, with
negative powers formed from the dual. Write $N=r+1$ for the
number of homogeneous coordinates. For $N\geq1$ and $d\geq2$,
put
\begin{equation}\label{eq-exponents}
 a_{N,d}=\frac{(d-1)^N-(-1)^N}{d},\qquad
 D=N(d-1)^{N-1},\qquad w=d(d-1)^{N-1}.
\end{equation}
The symbol $\Disc$ always denotes Demazure's \emph{divided}
discriminant, defined integrally in Section~\ref{sec-integral}.
It is not the unnormalized resultant of the partial derivatives.

\begin{samepage}
\begin{maintheorem}[The known relative discriminant in quotient convention]
\label{theorem-relative-discriminant}
Let $S$ be a scheme, $E$ a locally free sheaf of constant rank
$N\geq1$, $M$ an invertible sheaf, and
$\varphi:M\to\Sym^dE$ a morphism, with $d\geq2$.
Let $X\subset\mathbf P(E)$ be its equation locus. There is a
canonical section
\begin{equation}\label{eq-disc-line}
 \delta_\varphi\in
 \Gamma\bigl(S,M^{-D}\otimes(\det E)^w\bigr),
\end{equation}
whose scalar in local frames of $M$ and $E$ is the divided
discriminant of the representing form. Its formation commutes
with arbitrary base change.

If $\varphi$ is an invertible subbundle inclusion, then $X\to S$
is smooth if and only if $\delta_\varphi$ generates its line
bundle at every point. Here subbundle means a locally split
inclusion, equivalently that the form in every residue fibre
is nonzero. No Noetherian hypothesis or inversion of $d$ is
required.
\end{maintheorem}
\end{samepage}

The formation assertion is Mordant's Definition and
Proposition 6.2.7(1), expressed in the stated projective-bundle
convention \citep[p.~89]{Mordant2024}. The smoothness assertion is
the relative hypersurface specialization of Demazure's criterion,
in the all-ring formulation of \citet[Proposition 2.3]{Saito2011}.
Theorem~A specifies the line on which the corrected discriminant
lives. A nonzero element of the base ring is not enough: it must
be a unit locally, or equivalently nonzero in every residue field.
This distinction is necessary when the base has several fibres
or nilpotents.

For plane cubics both exponents in \eqref{eq-disc-line} equal
twelve. Their equality has a geometric interpretation.

\begin{maintheorem}[Adjunction and the cubic Hodge line]
\label{theorem-cubic-hodge-line}
In Theorem~A, suppose $N=d=3$ and $\varphi$ is a subbundle
inclusion. Write $p:X\to S$. Then the natural map
$\OO_S\to p_*\OO_X$ is an isomorphism.
If $p$ is smooth, the Hodge sheaf
$\Lambda=p_*\Omega^1_{X/S}$ is invertible, and there is a
canonical isomorphism
\begin{equation}\label{eq-hodge-line}
 \Lambda\simeq\det E\otimes M^{-1}.
\end{equation}
Thus the line in \eqref{eq-disc-line} is $\Lambda^{12}$.

In the smooth case, suppose $E$ has a filtration with successive
quotients $\OO_S,L^2,L^3$, where $L$ is invertible, and suppose
an isomorphism $\Omega^1_{X/S}\simeq p^*L^{-1}$ is given.
Then $M\simeq L^6$, $\Lambda\simeq L^{-1}$, and the
discriminant line is $L^{-12}$. A section of $p$ is not required.
\end{maintheorem}

The last assertion verifies the calculation on scan 005 without
assuming that pullback of line bundles is automatically injective:
the equality $p_*\OO_X=\OO_S$ supplies the descent. The symbol
$L$ there follows the tangent-line convention, so the Hodge line
is its dual. The filtration itself is a hypothesis of this
calculation; no construction of a Weierstrass presentation is
being asserted.

\subsection*{Credit and context}

The integral normalization, its coefficient degree and its
change-of-variables character are due to
\citet[\S5, Lemma 11, Definition 4 and Propositions 11--12]{Demazure2012}.
Mordant states the entire discriminant-line construction over an
arbitrary scheme. These are known theorems, used here with their
exact normalizations rather than reproved. The cubic Hodge
calculation is a specialization of the Euler and conormal
sequences, projective-space cohomology and the projection formula.
The contribution of this paper is the explicit comparison of
those results with the two archive leaves, including the
counterexamples to the incorrect degree and to an unrestricted
smoothness interpretation.

The following table separates the assertions in the leaves
from their mathematical resolution.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.65\textwidth}@{}}
\toprule
Archive assertion & Resolution and credit\\
\midrule
Cubic equation, scan~005 & Correct weight six; Theorem~B gives
the full adjunction and descent calculation.\\[0.4em]
Discriminant degree, scan~006 & The proposed degree is false in general;
Demazure's degree is $(r+1)(d-1)^r$. Example~\ref{example-cubic-degree}
gives twelve in place of six.\\[0.4em]
Smoothness criterion, scan~006 & Correct for
nonzero-fibre hypersurfaces with the divided integral
discriminant; Theorem~A gives the full line and base scope.\\[0.4em]
Equation ideal, scan~006 &
The map is $\pi^*M\otimes\OO(-d)\to\OO$ in our convention.
Proposition~\ref{proposition-equation-twist} verifies the sign;
it does not decide the doubtful final glyph.\\
\bottomrule
\end{tabular}
\end{center}

Saito's comparison with a Weierstrass equation also fixes a sign:
in his compatible Jacobian normalization the divided cubic
discriminant is the negative of the classical Weierstrass
discriminant \citep[\S5.3]{Saito2011}. The line
$\Lambda^{12}$ does not determine that sign.
Among recent AI-produced treatments, Hua's edition of the archive
gives the odd-rank quadratic half-discriminant and a ternary
quadratic example \citep[cotes 77 and 70]{Hua2026}.
Those are the quadratic specialization of the integral
normalization used here. The present argument uses the published
discriminant theorems and the explicit calculations below.

\subsection*{Proof overview}

The first issue is integral normalization: the partial-derivative
resultant has a predictable integer content, which must be
removed in the universal coefficient ring before any reduction
of characteristic. The second is the distinction between
rescaling an equation and changing projective coordinates.
Their characters give two different tensor factors in the
discriminant line. Mordant's theorem already carries out this
global construction. The nonzero-fibre hypothesis makes the
equation a relative effective Cartier divisor, where Saito's
smooth-divisor criterion applies.

For a cubic, the Euler sequence gives the determinant of the
ambient cotangent bundle, and the conormal line removes the
equation. The two degree-three twists cancel. Projective-space
cohomology then identifies $p_*\OO_X$ with $\OO_S$, allowing
the resulting line-bundle identity to descend to the base.
The conic and cubic examples isolate the two mistakes that an
uncorrected determinant or exponent would introduce.

\section{The integral invariant and the relative criterion}
\label{sec-integral}

This section fixes the known invariant and translates its
relative formulation into our convention. Let
$U=\mathbf Z[c_\alpha:|\alpha|=d]$ and
$F=\sum_{|\alpha|=d}c_\alpha X^\alpha$ in $N$ variables.
Normalize the multivariate resultant by
$\Res(X_1^{e_1},\ldots,X_N^{e_N})=1$.

\begin{theorem}[Demazure's integral discriminant]
\label{theorem-integral-discriminant}
With \eqref{eq-exponents}, there is a primitive polynomial
$\Disc_{N,d}\in U$ characterized by
\begin{equation}\label{eq-divided-discriminant}
 \Res(\partial_1F,\ldots,\partial_NF)
   =d^{a_{N,d}}\Disc_{N,d}(F).
\end{equation}
The positive content of the left side is exactly $d^{a_{N,d}}$.
For a degree-$d$ form $f$ over any ring $R$, evaluate this
integral polynomial on its coefficients to define $\Disc(f)$.
For $\lambda\in R$ and every $N\times N$ matrix $g$ over $R$,
\[
 \Disc(\lambda f)=\lambda^D\Disc(f),\qquad
 \Disc(f\circ g)=\det(g)^w\Disc(f).
\]
Evaluation commutes with every ring homomorphism. Over a field,
$\Disc(f)=0$ if and only if $f$ and all its partial derivatives
have a common nonzero zero after a finite field extension.
\end{theorem}

These are precisely \citet[\S5, Lemma 11, Definition 4,
Proposition 11(a)--(c),(e) and Proposition 12]{Demazure2012}.
Equation~\eqref{eq-divided-discriminant} is imposed over $U$,
where division by the positive content is unambiguous. Over a
ring where $d$ is a zerodivisor, it is the resulting integral
polynomial, not division in $R$, that defines $\Disc(f)$.
The fixed resultant convention also fixes the sign.

\begin{proof}[Convention specialization for Theorem~A]
Mordant's Definition and Proposition 6.2.7(1) applies to a
section of $\Sym^d(E_0^\vee)\otimes M_0$ and gives a section
of $M_0^D\otimes(\det E_0)^{-w}$. Set
$E_0=E^\vee$ and $M_0=M^{-1}$. The section is exactly
$\varphi$, and the resulting line is
$M^{-D}\otimes(\det E)^w$ as claimed. Its prescribed local
coefficient polynomial is the integral polynomial in
\eqref{eq-divided-discriminant}; polynomial evaluation gives
arbitrary base-change compatibility.

Suppose now that $\varphi$ is a subbundle. Its nonzero equation
on each projective-space fibre is a nonzerodivisor wherever
it vanishes. The fibrewise Cartier criterion therefore makes
$X$ a relative effective Cartier divisor
\citep[Tag 062Y, part (3)]{Stacks}. For $N\geq2$, trivialize
$E$ and $M$ over an affine open of $S$ and apply
\citet[Proposition 2.3]{Saito2011}: the local divided
discriminant is a unit exactly when the equation defines a
smooth divisor. This proves the asserted equivalence locally
on $S$. When $N=1$, the subbundle map
$M\to E^d$ is an isomorphism, so its equation locus in
$\mathbf P(E)=S$ is empty. Demazure's Example 3 gives
$\Disc(cX^d)=c$, a unit in each such frame, proving this
remaining case.
\end{proof}

No assertion that the zero scheme of $\delta_\varphi$ is
itself an effective Cartier divisor on an arbitrary base is
implicit here. Its local coefficient may be a zerodivisor,
or may vanish identically.

\section{The equation twist and two diagnostic forms}

This section records the elementary calculations that determine
the signs, coefficient degree and characteristic-two behavior
needed for the archive comparison.

\begin{proposition}[The equation map has negative twist]
\label{proposition-equation-twist}
A map $\varphi:M\to\Sym^dE$ defines its equation through
\[
 \pi^*M\otimes\OO_{\mathbf P(E)}(-d)
       \longrightarrow\OO_{\mathbf P(E)}.
\]
If $\varphi$ is a subbundle, this identifies its source with
the ideal sheaf of $X$. On $\mathbf P^1_k$ over a field,
$\Hom(\OO(1),\OO)=0$, whereas every nonzero linear form
defines a nonzero map $\OO(-1)\to\OO$.
\end{proposition}
\begin{proof}
Compose $\pi^*\varphi$ with the symmetric power of the
tautological quotient $\pi^*E\to\OO(1)$. This gives
$\pi^*M\to\OO(d)$; tensoring by $\OO(-d)$ gives the
displayed map. Its image is the equation ideal by definition.
In the subbundle case the relative Cartier assertion used in
Theorem~A shows that the local equation is a nonzerodivisor,
so the map is injective and identifies the ideal with its source.
Finally,
$\Hom(\OO(1),\OO)=H^0(\mathbf P^1_k,\OO(-1))=0$ by
EGA~III, Proposition 2.1.12 \citep{EGAIIIone}, while a
nonzero degree-one polynomial yields the stated negative-twist
map by the same construction.
\end{proof}

\begin{example}[A smooth conic in characteristic two]
\label{example-characteristic-two-conic}
For $q=ax^2+by^2+cz^2+u xy+v xz+t yz$, one has
\begin{equation}\label{eq-conic-discriminant}
 \Disc(q)=4abc-at^2-bv^2-cu^2+uvt.
\end{equation}
In particular $x^2+yz$ over $\mathbf F_2$ is smooth and
has divided discriminant $1$, although the resultant of
its three partial derivatives is zero.
\end{example}
\begin{proof}
The partial derivatives are linear forms with matrix
\[
 H=\begin{pmatrix}2a&u&v\\u&2b&t\\v&t&2c\end{pmatrix}.
\]
Their resultant is its determinant. Direct expansion gives
\[
 \det H=8abc-2at^2-2bv^2-2cu^2+2uvt.
\]
For $N=3,d=2$, the exponent $a_{N,d}$ in
\eqref{eq-divided-discriminant} is one. Dividing this
integer polynomial by two proves \eqref{eq-conic-discriminant};
this is also Demazure's Example 6. On specializing to
$x^2+yz$, the integral divided value is $-1$, which becomes
$1$ over $\mathbf F_2$. The partial derivatives in
characteristic two are $0,z,y$. A common zero of the equation
and these derivatives over any field extension has
$y=z=0$ and then $x^2=0$, hence $x=0$. There is no critical
projective point, so the conic is smooth by Theorem~A.
Its partial-derivative resultant is zero because its first
partial derivative is zero.
\end{proof}

\begin{example}[The coefficient degree of a plane cubic]
\label{example-cubic-degree}
For $f_\lambda=\lambda(x^3+y^3+z^3)$ over
$\mathbf Q[\lambda]$,
\[
 \Res(\partial_x f_\lambda,\partial_y f_\lambda,
                 \partial_z f_\lambda)=3^{12}\lambda^{12},
 \qquad
 \Disc(f_\lambda)=3^9\lambda^{12}.
\]
Consequently the proposed coefficient degree six on scan 006
is false; the degree is twelve.
\end{example}
\begin{proof}
The three partial derivatives are $3\lambda x^2$,
$3\lambda y^2$ and $3\lambda z^2$. The resultant has degree
four in each of these three scalar coefficients, so its
normalized monomial value is $(3\lambda)^{12}$; equivalently
this is Demazure's \S5, Example 1. Formula
\eqref{eq-exponents} gives $a_{3,3}=(2^3+1)/3=3$, and division
by $3^3$ gives the displayed divided discriminant. A
homogeneous coefficient polynomial of degree six with
nonzero value at $f_1$ would instead scale as $\lambda^6$,
which is incompatible with this identity.
\end{proof}

The parameter value $\lambda=0$ is used only for the
polynomial-degree comparison. The equation is not a
subbundle family over the whole affine parameter line.
On its open set $\lambda\ne0$ it is a smooth cubic family.

\section{Adjunction and the Hodge line}

This section proves Theorem~B by specializing the standard
exact sequences, with the base descent included.
Since the cubic equation is a relative effective Cartier
divisor, Proposition~\ref{proposition-equation-twist} gives
\begin{equation}\label{eq-cubic-ideal}
 0\longrightarrow\pi^*M\otimes\OO(-3)
  \longrightarrow\OO_{\mathbf P(E)}
  \longrightarrow i_*\OO_X\longrightarrow0,
\end{equation}
where $i:X\hookrightarrow\mathbf P(E)$.
EGA~III, Proposition 2.1.15, applied with projective
relative dimension two, gives
\[
 \pi_*\OO=\OO_S,\qquad
 \pi_*\OO(-3)=0,\qquad R^1\pi_*\OO(-3)=0.
\]
These formulas hold over an arbitrary ring, as in
Proposition 2.1.12 of the same source; see also
\citet[Tag 01XT]{Stacks}. The projection formula with the
invertible sheaf $M$ \citep[Tag 01E8]{Stacks} therefore
shows, by applying $\pi_*$ to \eqref{eq-cubic-ideal}, that
the natural map $\OO_S\to p_*\OO_X$ is an isomorphism.
Smoothness of $p$ has not been used in this step.

Assume now that $p$ is smooth. The relative Euler sequence
in quotient convention is
\[
 0\longrightarrow\Omega^1_{\mathbf P(E)/S}
 \longrightarrow\pi^*E\otimes\OO(-1)
 \longrightarrow\OO\longrightarrow0.
\]
It is the functorial projective-bundle form of
\citet[Tag 0FMH]{Stacks}. On the graded algebra $\Sym E$,
relative differentials of degree-one generators transform
by the frame matrix. Hence the Euler maps and their
sheafified kernels glue. Taking the determinant gives
\begin{equation}\label{eq-ambient-canonical}
 \det\Omega^1_{\mathbf P(E)/S}
       \simeq\pi^*\det E\otimes\OO(-3).
\end{equation}
The conormal line of the cubic is
$p^*M\otimes\OO_X(-3)$
\citep[Tag 0B3P]{Stacks}. Smoothness of $X/S$ makes
the conormal sequence short exact
\citep[Tag 06AA]{Stacks}:
\[
 0\longrightarrow p^*M\otimes\OO_X(-3)
 \longrightarrow i^*\Omega^1_{\mathbf P(E)/S}
 \longrightarrow\Omega^1_{X/S}\longrightarrow0.
\]
Here the last term has rank one, since a nonzero smooth
cubic in a projective plane has relative dimension one.
Taking determinants and using \eqref{eq-ambient-canonical}
therefore yields
\begin{equation}\label{eq-cubic-adjunction}
 \Omega^1_{X/S}\simeq p^*(\det E\otimes M^{-1}).
\end{equation}
The projection formula and $p_*\OO_X=\OO_S$ give
\eqref{eq-hodge-line}. Since $D=w=12$, this also identifies
the discriminant line with $\Lambda^{12}$.

Finally, the indicated filtration gives
$\det E\simeq L^{2+3}=L^5$. Push the specified
isomorphism $\Omega^1_{X/S}\simeq p^*L^{-1}$ forward
and apply the projection formula once more. It follows that
\[
 \det E\otimes M^{-1}\simeq L^{-1},
 \qquad M\simeq L\otimes\det E\simeq L^6.
\]
Consequently $\Lambda\simeq L^{-1}$ and the
discriminant line is $L^{-12}$. This proves all of
Theorem~B.

\begin{remark}[Comparison with the classical Weierstrass sign]
\label{remark-weierstrass-sign}
For the Jacobian Weierstrass equation associated with a
ternary cubic in Saito's conventions, his \S5.3 gives
$\Disc(F)=-\Delta$, where $\Delta$ is the classical
Weierstrass discriminant. In particular the Fermat cubic
has $\Disc(F)=3^9$ and the associated $\Delta=-3^9$.
There is no further numerical factor in that comparison.
We keep the divided-discriminant sign throughout; the
identification with $\Lambda^{12}$ alone does not choose it.
This is a known comparison, not an additional theorem here.
\end{remark}

\section{Boundary cases and remaining questions}

This section specifies the exact boundary of the smoothness
claim and the documentary questions left by the leaves.

\begin{example}[The zero equation]
\label{example-zero-equation}
Let $S$ be nonempty and let $\varphi=0$ in Theorem~A.
Then $X=\mathbf P(E)$ is smooth over $S$, but
$\delta_\varphi=0$ and does not generate its line.
\end{example}
\begin{proof}
The ideal of the zero equation is zero, so its equation
locus is the ambient projective bundle, which is smooth.
The polynomial $\Disc$ is homogeneous of positive
coefficient degree $D$, and hence evaluates to zero at
the zero form. On a nonempty base the zero section does
not generate an invertible sheaf.
\end{proof}

This also explains the qualification needed in the
smoothness sentence following Mordant's formation
theorem \citep[Definition and Proposition 6.2.7(2)]{Mordant2024}:
if it is read for arbitrary sections, it requires the
nonzero-fibre hypothesis or the smooth-divisor formulation.
The formation assertion in part (1) remains valid for
every section. In the archive, forms are parametrized
projectively, which already supplies their nonzero-fibre
condition.

\begin{samepage}
\begin{proposition}[Linear forms and one-variable forms]
\label{proposition-boundary-ranks}
A subbundle inclusion $M\hookrightarrow E$ defining a
degree-one equation cuts out a smooth relative hyperplane;
the corresponding discriminant invariant may be taken to
be $1$. For rank $N=1$ and degree $d\geq2$, a subbundle
inclusion $M\hookrightarrow E^d$ has empty equation locus
and generating divided discriminant.
\end{proposition}
\begin{proof}
A degree-one subbundle can locally be made the first
coordinate line of $E$. Its equation is then $X_1=0$,
which defines $\mathbf P^{N-2}_S$ when $N\geq2$ and
the empty scheme when $N=1$. Thus every such equation
is smooth and the singular parameter locus is empty;
the constant $1$ is the invariant for this case.
For $N=1,d\geq2$, the map between invertible sheaves
is an isomorphism. In local frames its form is $cX^d$
with $c$ a unit; Demazure's Example 3 gives
$\Disc(cX^d)=c$. This proves the second assertion.
\end{proof}
\end{samepage}

No unresolved mathematical step remains in the two
archive claims as formulated here. The working hand of
the unsigned leaves and the doubtful final twist glyph
are documentary questions. The negative twist proved
above is not an emendation of that glyph. The statements
also make no assertion about multiplicities of the
discriminant on a singular base or about constructing
the assumed cubic filtration.

\subsection*{Method and records}

The mathematics and text are AI-produced by GPT-6 Astra
(OpenAI), ChatGPT Pro mode, on 29 November 2026. Checks
by the same model included a separate reconstruction
of the main statements before exposure to their proofs,
source comparison, and symbolic calculations. Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic)
at effort max read every proof and every page and recomputed the
examples; the citations of EGA~III were checked against the French
edition of the EGA, FGA and SGA site
\url{https://kokunoyumeto.github.io/ega-fga-sga/}. No human
or formal verification of this paper is claimed.
The \emph{Discriminant normalization checks} program
and its computation records are available through the
\href{\workbenchurl}{Schemes and Moduli Workbench}.
The \href{\recordurl}{Mathematics Workbenches} provide
the permanent record address for this series.
The exposition and deductions in this paper are
dedicated to the public domain under CC0 1.0.

\begingroup
\small
\setlength{\bibsep}{2pt}
\hyphenpenalty=10000
\exhyphenpenalty=10000

\endgroup
\end{document}